\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}
\hypersetup{
  pdftitle={Uniform-Marginal Nonlinear Sum-of-Squares, Sherali--Adams, and All-Prime Polynomial Calculus Lower Bounds for Explicit Unsatisfiable Circuits},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Boolean circuits and bounded-degree proof systems}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\E}{\mathbb E}
\newcommand{\PE}{\widetilde{\mathbb E}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\out}{y_{\mathrm{out}}}
\newcommand{\dx}{d_x}
\newcommand{\dy}{d_y}
\newcommand{\eps}{\epsilon}
\newcommand{\cyc}[1]{\Z/#1\Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\calA}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\calS}{\mathcal S}
\newcommand{\calW}{\mathcal W}
\newcommand{\calR}{\mathcal R}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\spanof}{span}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\decl}[1]{\texttt{\detokenize{#1}}}
\begin{document}

\preprinttitle{Uniform-Marginal Nonlinear Sum-of-Squares,\\
Sherali--Adams, and All-Prime Polynomial Calculus\\
Lower Bounds for Explicit Unsatisfiable Circuits}
{Zachary A. Hampton and Bilal Khan}
{School of Computer Science and Engineering, California State University, San Bernardino\\
\{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Can low-degree gate equations certify that a Boolean circuit never accepts
if every tested set of primary inputs has its exact uniform distribution?
For each fixed $0<\epsilon<1/2$ we give explicit circuits computing zero
at every sufficiently large input length $n$. A linear-size running XOR
admits a common sum-of-squares and Sherali--Adams witness of output mean
one, with input degree $\lfloor\epsilon n\rfloor$ and linear gate degree.
A second witness of mean one-half maximizes every specified regional
Shannon entropy and every concave Kikuchi sum of them. The first witness
matches the true gate-factor Bethe entropy. For each fixed integer $a\ge 1$,
a second family uses $O_{\epsilon,a}(n\log n)$ gates and nonlinear
increments modulo a product of two primes. It admits a common witness
of mean one at the same input degree and gate degree
$d=\Theta_{\epsilon,a}(n/\log n)$. Even with output one asserted,
there is no degree-$d$ polynomial calculus refutation over any prime
field separately. The obstruction survives repeated exchanges of
forbidden patterns on at most $d$ bits between the relaxation and
degree-$d$ calculi over all residue rings of moduli from $2$ to $n^a$.
We prove positivity by compressing proportional Fourier columns and
lifting through minimum-weight code coset representatives.
This work relied extensively on AI assistance under human direction.
\end{abstract}

{\centering\small
\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/UniformMarginal_SoS_PC}\par}

\section{Introduction and results}\label{sec:intro}

Let $C$ be an acyclic Boolean circuit. Under a uniform random input, the
expectation of its output is its acceptance probability. The Boolean
equations for the gates determine every wire once the inputs are fixed.
Thus an exact joint distribution with uniform inputs and valid gates
computes this probability. What happens when we keep only small joint
distributions and a positive semidefinite matrix of low-degree moments?

Uniformity places a significant restriction on examples for this question.
For instance, if acceptance forces a parity check on three primary bits,
a local law containing those bits cannot both be uniform and satisfy the
check surely. We arrange that each step of an accepting computation
looks possible, while summing all the steps proves that acceptance is
impossible. The order of the steps controls how many inputs a short
derivation of that contradiction would have to expose.

Throughout, the gates are fan-in-two AND and OR and unary NOT, with
unrestricted reuse. Size counts gates. Explicitness means deterministic
polynomial-time construction given $1^n$, for fixed parameters. Write
$\dx=\floor{\eps n}$ and $\gamma=1/2-\eps$. Input and gate degrees are
charged separately. A common witness gives both consistent nonnegative
local laws (Sherali--Adams, or SA) and positivity on squares
(sum-of-squares, or SoS), with the same mixed moments. Precise conventions
appear in \secref{sec:models}.

A typical mixed test reads a few intermediate sums and many input
bits. In the XOR circuit each step exposes just one input. In the
modular circuit even one increment can depend on a whole block of
inputs. We use a binary code to ensure that learning a few bits in
each of many blocks reveals nothing about their increments.

\begin{theorem}[Running XOR]\label{thm:xor}
For every fixed $0<\eps<1/2$ there is a constant $R$ given in
\eqref{eq:xor-parameters} such that, for every sufficiently large $n$,
an explicit circuit of size $O_\eps(n)$ computes zero and admits a
common witness at bidegree
\[
        (\dx,\dy)=\left(\floor{\eps n},
                 \floor{\frac{\gamma n}{100R}}\right).
\]
All tested input marginals are exactly uniform. The local equation
$\out=1$ holds, so $\PE[\out]=1$. Without this output constraint a
second common witness has $\PE[\out]=1/2$.
\end{theorem}

\begin{theorem}[Entropy comparisons]\label{thm:entropy}
For the running XOR, consider the input and prefix regions and complete
deterministic extensions in \secref{sec:entropy}, with no output constraint.
In the model with the raw Gram constraint, the mean-$1/2$ witness
simultaneously maximizes every regional Shannon entropy and every linear
combination of these entropies that is concave on the feasible set.
An SA-only version holds using the common-region closure defined there.
The output-one witness has the same raw regional entropies and the
same gate-factor Bethe entropy as the true uniform-input computation.
\end{theorem}

\begin{theorem}[Modular circuit]\label{thm:mod}
Fix $0<\eps<1/2$ and an integer $a\ge1$. For every sufficiently large
$n$ there is an explicit $O_{\eps,a}(n\log n)$-gate circuit computing
zero, with internal increments nonlinear over $\F_2$. It admits a common
witness at bidegree $(\dx,d)$ with exact uniform input marginals
and the pin $\out=1$, hence $\PE[\out]=1$. The degree
$d=\Theta_{\eps,a}(n/\log n)$ is specified in
\eqref{eq:mod-bounds}. For this same circuit the Boolean and gate equations
together with $\out=1$ have no polynomial calculus (PC) refutation of
total degree at most $d$ over any prime field, considered separately.
\end{theorem}

\begin{theorem}[Repeated exchanges]\label{thm:exchange}
Under the hypotheses of \thmref{thm:mod}, run degree-$d$ PC over
each $\cyc{M}$, $2\le M\le n^a$, together with the common relaxation.
After any finite sequence of legal exchanges of forbidden patterns on
at most $d$ bits, the relaxation remains feasible and no participating
calculus derives $1=0$. An export must be a derived indicator equation
or an exclusion by every feasible sending law under the imports so far,
as specified in \secref{sec:exchange}.
\end{theorem}

\paragraph{Context.}
The algorithmic motivation comes from the role of faster circuit
algorithms in complexity theory \citep{Williams2013,Williams2014}.
We isolate one proposed test, maximizing relaxed acceptance subject to
uniform input marginals. Our examples give optimum one on instances of
true acceptance probability zero. They therefore defeat this test both
for distinguishing zero from at least one-half and for additive
$1/8$ estimation. The construction itself supplies an efficient way to
recognize the cancellation in these examples.

For background on semialgebraic proof systems see
\citet{FlemingEtAl2019}. Relevant lower bounds include knapsack
\citep{Grigoriev2001} and constraint satisfaction problems
\citep{Schoenebeck2008,KothariEtAl2017}. We impose an additional
requirement on a distinguished set of variables, namely the uniform
law on every tested subset of the primary inputs. Polynomial calculus
originates in the work of \citet{CleggEtAl1996}. Degree separations
between characteristics \citep{BussEtAl2001} and lower bounds for
nonbinomial systems \citep{AlekhnovichRazborov2003} motivate keeping
track of the coefficient ring. Here the circuit is fixed before the
prime is chosen. The witness for a PC lower bound may depend on the
prime.

\paragraph{Proof strategy.}
Both constructions give each walk on a finite torus its own input data,
then group visits by vertex. A selection with few changes along this
order nearly selects whole vertex buckets. Mixing forces many walks to
notice such a selection. For XOR this prevents two short certificates
from producing a contradictory character. For modular addition it
prevents phase inconsistency along arbitrarily long paths of local
identities. The modular labels are slightly biased. Quantifying this
bias gives strict positivity after a matrix compression, which in turn
identifies the exact local support needed to exchange information with PC.

\section{Local laws, degrees and proofs}\label{sec:models}

Use physical bit variables $x_1,\ldots,x_n$ and $y_1,\ldots,y_S$ for
inputs and gate outputs. The Boolean axiom for each bit $z$ is
$z^2-z=0$. For a gate with output $y$ and arguments $u,v$, the
Tseitin encoding uses the appropriate equation
\[
     y-uv=0,\qquad y-u-v+uv=0,\qquad y-(1-u)=0.
\]
Constants may be hardwired. One can generate zero as $x_1\land\neg x_1$
and one by negating zero. In the modular construction such constant
wires can be evaluated as constants throughout. The extra equations
then hold pointwise. The optional output equation is $\out-1=0$.

\begin{definition}[Common witness]\label{def:common}
A polynomial has bidegree at most $(u,v)$ if every monomial has total
input degree at most $u$ and total gate degree at most $v$. A common
witness is a real linear functional $\PE$ on this space with
$\PE[1]=1$ and the following properties.
\begin{enumerate}
\item For every set of at most $u$ input bits and $v$ gate bits the
moments are those of a probability law, consistent on overlaps. For
input sets the law is uniform. Equivalently, for a pattern $\tau$ on
a set $J$ its mass is the nonnegative number
\[
 \PE[I_\tau],\qquad
 I_\tau=\prod_{z\in J:\,\tau(z)=1}z
         \prod_{z\in J:\,\tau(z)=0}(1-z),
\]
equal to $2^{-|J|}$ on inputs alone. Products on bits are evaluated
with their Boolean values.
\item $\PE[f^2]\ge0$ for every polynomial of bidegree at most
$(\floor{u/2},\floor{v/2})$. This includes all cross terms between
input and gate monomials.
\item If $\calA$ denotes the listed axiom polynomials, then $\PE$
annihilates
\begin{equation}\label{eq:span}
 \spanof_{\R}\{mh:h\in\calA,\ m\text{ a monomial},\
       \deg_x m+\deg_x h\le u,\ \deg_y m+\deg_y h\le v\}.
\end{equation}
Here degrees are ordinary polynomial degrees before Boolean reduction.
\end{enumerate}
\end{definition}

The indicator formula gives consistency by summing the two extensions
of a pattern. In our constructions we also verify the axioms pointwise
on local laws enlarged to include the necessary gate data. Thus the
laws satisfy local support tests and all allowed multiples, including
products by subcube indicators. The full uniform law on the $n$ inputs
may be attached as a separate region agreeing on all overlaps. The
degree bound on mixed tests is unchanged. Restriction gives total
degree $\min(u,v)$.

The span in \eqref{eq:span} is important. Let $J_0$ be the full ideal
generated by the Boolean and gate equations. Eliminating gates in
topological order replaces $\out$ modulo $J_0$ by the circuit polynomial
in $x$. Its multilinear reduction vanishes on the cube for either of
our circuits. A multilinear polynomial vanishing there is zero, by
successive interpolation at zero and one. Hence $\out\in J_0$, and
adding $\out-1$ gives the unit ideal. Even degree zero in the intersection
of that enlarged ideal with a degree cutoff contains $1$. We claim
vanishing only on the span of individually permitted multiples.

\begin{definition}[Polynomial calculus]\label{def:pc}
Over a commutative coefficient ring, identify a line $f=0$ with $f$.
One can introduce axioms, form scalar linear combinations of previous
lines and multiply a previous line by a single variable. A degree-$d$
proof has total degree at most $d$ on every line. A refutation ends in
$1$. We also allow Boolean multilinearization, including immediately
after a variable multiplication if the resulting line fits. Over a
residue ring the scalars belong to that ring.
\end{definition}

PC may reuse a low-degree consequence after cancellations. Consequently,
annihilating \eqref{eq:span} alone would not prove our PC theorem.
We prove a separate invariant stable under each multiplication.

\section{A common walk on the torus}\label{sec:walk}

We use a lazy variant of the shear constructions associated with
\citet{Margulis1973} and \citet{GabberGalil1981}. We give the estimate
for the specific generators we need. For $b\ge2$ let
$V_b=(\cyc b)^2$, identified after scaling with the $b$-torsion points
of $\mathbb T^2=(\R/\Z)^2$. The operator $P$ averages sixteen
equally weighted permutations. Eight are the identity, four translate
by $\pm e_1,\pm e_2$, and the remaining four are
\[
        (x,y)\mapsto(x\pm3y,y),\qquad
        (x,y)\mapsto(x,y\pm3x).
\]
The choices stay distinct as labels even when the permutations agree.
All inner products on functions below use normalized counting measure.
Let $J$ be projection onto constants.

\begin{lemma}[Uniform gap]\label{lem:gap}
The operator $P$ is self-adjoint and positive semidefinite, and
$\norm{P-J}_{2\to2}\le1-\lambda$ with $\lambda=1/8192$.
\end{lemma}
\begin{proof}
Inverses occur with the same weights. The non-stay average is a
self-adjoint contraction, so averaging it with the identity gives
spectrum in $[0,1]$. For the sixteen permutations $U$ acting on
functions,
\[
  \ip f{(I-P)f}=\frac1{32}\sum_U\norm{Uf-f}_2^2.
\]
Put $h=1/16$. If the gap were smaller than $h^2/32$, a mean-zero
unit vector $f$ would move by less than $h$ under every choice.

Use the characters $\exp(2\pi i(kx+\ell y)/b)$. Orthogonality follows
by summing geometric series in each coordinate, so the squared Fourier
coefficients of $f$ form a probability measure $\mu$ on nonzero
frequencies. Represent them by $(u,v)=(k/b,\ell/b)$ in
$[-1/2,1/2)^2$. The squared displacement under translation by $e_1$
is the integral of $4\sin^2(\pi u)$ against $\mu$. On $|u|\ge1/8$
this factor exceeds $1/2$. Applying both translation bounds gives
\[
        \mu\bigl((-1/8,1/8)^2\bigr)\ge1-4h^2.
\]
In frequency space the dual shears again run through the four shears.
For each such permutation $U$ and set $E$, the mass difference
$|\mu(UE)-\mu(E)|$ is at most $2h$. Indeed, the $\ell_1$ distance
between the squared moduli of two unit vectors is at most twice their
$\ell_2$ distance, by Cauchy--Schwarz.

Off zero split the small square into $|u|\ge|v|$ and $|v|>|u|$.
On each piece change the smaller coordinate, the second on ties, by
adding or subtracting three times the larger. The changed magnitude
is at least twice the old maximum and strictly below $1/2$. There
is no wraparound. The new dominant coordinate identifies the piece,
and the sign of the product identifies the chosen sign. These four
images are therefore disjoint. Their total mass is at least
$2(1-4h^2)-8h=47/32>1$, a contradiction.
\end{proof}

\paragraph{Walk enumeration.}
For a positive integer $\ell$, a step of $P^\ell$ has
$D=16^\ell$ descriptions. A walk of $t$ vertices is a starting point
and $t-1$ descriptions. Enumerate all $b^2D^{t-1}$ walks, keeping
multiplicities. Each vertex receives $D^{t-1}$ visits at every fixed
time, since each fixed sequence of descriptions acts by permutations
on starting points. We list visits in vertex buckets of size $tD^{t-1}$,
in lexicographic vertex order and then by time and walk description
(including the starting point). This is the \emph{bucket order}.
The chronological order on one walk is its \emph{walk order}. The
distinction matters even for two visits of one walk to the same vertex.

\section{A linear-size running XOR}\label{sec:xor}

\subsection{Ordering the letters}

Take $t$ to be the least positive even integer with $2^{-t}\le\gamma/4$
and $\ell$ the least positive integer with
$(1-\lambda)^\ell\le\gamma/(4t)$. Set
\begin{equation}\label{eq:xor-parameters}
 D=16^\ell,\qquad R=tD^{t-1},\qquad
 b=\floor{\sqrt{n/D^{t-1}}},\qquad M=b^2D^{t-1},\qquad T=tM .
\end{equation}
Here $M=n-O_\eps(\sqrt n)$. Label the walks by $M$ distinct input
indices in $[n]=\{1,\ldots,n\}$. Write $a_1,\ldots,a_T$ for the labels
of their visits in bucket order. Every used letter occurs exactly
$t$ times. In particular $a_1\ne a_2$ for large $n$, since there are
multiple walks starting at the first vertex.

Write $\floor{z}_2=2\floor{z/2}$ for rounding down to an even integer.
Our allowances for raw input and prefix coordinates are
\[
 A=\floor{(\eps+\gamma/4)n}_2,\qquad
 B=\floor{\gamma n/(8R)}_2 .
\]
For $I\subseteq[T]$ let $F(I)$ be the set of letters with odd
multiplicity in $I$ and let
$\partial I=\{j<T:\one_I(j)\ne\one_I(j+1),\ j\ge1\}$.

\begin{lemma}[Odd letters]\label{lem:odd}
For all sufficiently large $n$,
\[
       T/3\le |I|\le2T/3,\quad |\partial I|\le B
       \quad\Longrightarrow\quad |F(I)|>A .
\]
\end{lemma}
\begin{proof}
Round the membership of each bucket to the membership of its first
slot. Each nonconstant bucket contains a change, so at most $RB$
slots change. Let $f$ equal $-1$ on the selected vertices and $1$
elsewhere. Since $T=Rb^2$,
\[
 |\E f|\le 1/3+2RB/T\le1/3+\gamma n/(4T)<1/2
\]
eventually. Let $U_f$ be multiplication by $f$. For the uniform walk
$(V_1,\ldots,V_t)$ of \secref{sec:walk}, the mean product
$\E\prod_i f(V_i)$ equals
$\ip{\one}{U_f(P^\ell U_f)^{t-1}\one}$. Replacing all transitions
by $J$ gives $(\E f)^t$. Each replacement changes this scalar by at
most $\gamma/(4t)$ by \lemref{lem:gap}, since every other factor is
a contraction. The absolute mean product is at most
$2^{-t}+(t-1)\gamma/(4t)<\gamma/2$.
A negative product means odd multiplicity after rounding. Undoing a
slot change alters the number of odd letters by at most one. Therefore
\[
 |F(I)|\ge\frac M2(1-\gamma/2)-\gamma n/8
       \ge(1/2-3\gamma/8)n-O_\eps(\sqrt n)>A,
\]
using $\eps+\gamma/4=1/2-3\gamma/4$.
\end{proof}

\subsection{The circuit and two raw functionals}

The circuit starts with the wire $x_{a_1}$. At position $j\ge2$ its
arguments are the preceding parity bit and $x_{a_j}$. Form both
negations, then the four AND minterms $m_{00},m_{01},m_{10},m_{11}$
testing the four argument pairs. Form
\[
    u=m_{01}\lor m_{10},\qquad v=m_{00}\lor m_{11},\qquad
    u\land\neg v .
\]
Exactly one minterm is true, so the last wire is XOR. The ten gates
per step give size $10(T-1)$ and the final bit is zero, by even
multiplicity. This choice of gadget will also give the Bethe identity.

Use signs $X_i=(-1)^{x_i}$ and formal prefix signs $P_1,\ldots,P_T$
with $P_0=1$. In the raw character group $P_1$ is a separate coordinate,
even though the first physical wire is $x_{a_1}$. We enforce
$X_{a_1}P_1=1$ by the first step. Write $X_U=\prod_{i\in U}X_i$
and $P_V=\prod_{j\in V}P_j$. A character $X_UP_V$ is admitted when
$|U|\le A$ and $|V|\le B$. A raw region is any set of coordinates
satisfying those same bounds.

For $I\subseteq[T]$ and $l\in\{0,1\}$ put
\[
     L(I,l)=X_{F(I)}P_{\partial I}P_T^{\one_I(T)\xor l}.
\]
The product of the step characters $P_{j-1}X_{a_j}P_j$ for $j\in I$
is $L(I,0)$. Products of the $L$'s correspond to symmetric difference
of the sets and addition of flags modulo two.

\begin{lemma}[Two closures]\label{lem:closures}
Each of the following assignments to admitted characters is normalized,
and its nonzero characters are closed under products whenever the
product is admitted. The assigned values multiply on such products.
\begin{enumerate}
\item Give $L(I,l)$ value $(-1)^l$ for $|I|<T/3$ whenever admitted.
Give every other admitted character value zero.
\item Start with $1$ and all singleton step characters $L(\{j\},0)$.
Take the least set closed under admitted products, give its members
value one and give all other admitted characters zero.
\end{enumerate}
Both assignments vanish on every nonconstant pure input character.
Their values on $P_T$ are $-1$ and $0$, respectively.
\end{lemma}
\begin{proof}
The interior boundary determines $I$ up to complement, because the
first membership and the changes determine the rest. Hence there is
at most one small $I$ for a character, and its $P_T$ exponent determines
the flag. The formal distinction of $P_1$ from $X_{a_1}$ is used here.
If two small sets combine, their symmetric difference has size below
$2T/3$. When the product is admitted, \lemref{lem:odd} forces this
size below $T/3$. This proves the first closure and shows inductively
that every generated character in the second has a small representation
with flag zero. The empty set represents the identity with flag zero.
An empty interior boundary forces the small set to be empty. This
leaves only the constant among pure input characters, and represents
$P_T$ only with flag one.
\end{proof}

\begin{lemma}[Local laws and a common Gram matrix]\label{lem:xor-gram}
Each assignment defines consistent laws on the raw regions. For any
list of characters whose pair products are admitted, the matrix of
assigned values of those products is positive semidefinite.
\end{lemma}
\begin{proof}
In a region the nonzero characters form a subgroup of the binary
character group. Their values are a homomorphism to $\{1,-1\}$.
Choose a binary basis of their exponent vectors and extend it to a
basis on the region. Prescribe the first basis signs according to the
homomorphism and choose the remaining signs independently and uniformly.
The invertible basis change gives a uniform law on an affine subspace.
Every character outside the subgroup uses some free basis sign and
has mean zero. The assigned moments determine the law, since every
point indicator is a product of factors $(1\pm X_i)/2$ or
$(1\pm P_j)/2$. This also proves consistency.

In a list as in the statement, relate two indices when their product
has nonzero value. Reflexivity and symmetry are immediate. For
transitivity the common character squares to $1$, so closure applies
to the product of the two links. Within any class choose a representative
and let $s_i$ be the value of the link from $i$ to it. The entries in
that class are $s_i s_j$. Between classes they are zero. Thus the
quadratic form is a sum of squares.
\end{proof}

\subsection{Physical wires}

\begin{proof}[Proof of \thmref{thm:xor}]
A step character has value one in either assignment and hence equals
one surely in any region containing it. The first gives the required
alias. For each later step use the preceding prefix and current input
as arguments for the internal gates, and read the step output as
$(1-P_j)/2$. The step identity makes this readout agree with the
gadget. At step two one may use the physical input $x_{a_1}$ directly
as the preceding bit, with its equality to the formal prefix enforced
on the enlarged region.

For a set of physical wires include its queried inputs and, for each
gate, its step input and both step endpoints. Include $x_{a_1}$ if
the first alias is needed. All internal gates of a step can be evaluated
from these data. Even after adjoining one gate equation, at most
$\dx+\dy+3$ inputs and $2\dy+4$ prefixes suffice. Indeed a step
adds one input and at most two prefixes, and the alias costs at most
one extra input. These bounds are at most $A,B$ eventually, with
linear slack. Thus pushing forward the raw laws gives consistent
physical laws. All Boolean and gate equations hold pointwise with
the variables of an allowed multiplier present. Linearity yields
\eqref{eq:span}. The first assignment also enforces $\out=1$.
The input and output assertions follow from \lemref{lem:closures} by
the change from signs to bits.

Finally expand each substituted monomial of half bidegree in binary
characters. Every pair of resulting characters fits the raw bounds
on taking its product, by the preceding count for the union of two
half-degree monomials. Their entries in the expansion of the square
are exactly the moments of the local laws. The single matrix in
\lemref{lem:xor-gram} therefore gives positivity for an arbitrary
linear combination of monomials. The fixed walk parameters give
polynomial construction time and the asserted linear size.
\end{proof}

\section{What the entropy tests see}\label{sec:entropy}

Use the raw regions from \secref{sec:xor}. A feasible family consists
of consistent laws on all of them with uniform input marginals and the
step identities, without a pin on the terminal sign. In the Gram model
we also require positivity of the matrix indexed by all characters with
at most $A/2$ inputs and $B/2$ prefixes. A region may be extended by
any complete deterministic gadgets whose raw coordinates it contains,
keeping the original coordinates. Such extensions preserve its entropy.
We use base-two Shannon entropy $H(\mu)=-\sum_z\mu(z)\log_2\mu(z)$,
with $0\log_2 0=0$. A Kikuchi sum here means a fixed weighted sum of
these regional entropies, allowing signed counting numbers.

\begin{lemma}[Three characters in the Gram matrix]\label{lem:majority}
If $\alpha,\beta,\alpha\beta$ are admitted, a common character
translation puts $1,\alpha,\alpha\beta$ inside the two half-bounds.
Consequently every feasible Gram solution assigns value one to every
character generated by the second closure of \lemref{lem:closures}.
\end{lemma}
\begin{proof}
In a group of coordinates with allowance $2r$, view the three characters
as three binary strings. Their pairwise distances are at most $2r$.
Add their coordinatewise majority to all three. The resulting supports
are disjoint, since at most one string differs from the majority at
each position. If a size $s$ exceeds $r$, both others are at most
$2r-s$. Flip a common set of $s-r$ coordinates of the largest support
in all strings. Each size is now at most $r$. Apply the argument to
the two groups separately.

The three translated indices have unit Gram vectors. If $\alpha$ and
$\beta$ both have moment one, the first two and the last two vectors
have inner product one. They coincide, forcing the moment of
$\alpha\beta$ to be one. Induction from the step identities proves
the claim.
\end{proof}

\begin{proof}[Proof of the maximality assertions in \thmref{thm:entropy}]
In each region let $s$ count the assignments satisfying the generated
identities. The second witness is uniform on these $s$ assignments
by \lemref{lem:xor-gram}. By \lemref{lem:majority} all competitors
are supported on this set. Concavity of $-z\log_2 z$ bounds their
entropies by $\log_2 s$, with equality for the uniform law. Along the segment from that law $\mu$ to any feasible
law $\nu$ the initial derivative is
\[
 \left.\frac{d}{dt}H((1-t)\mu+t\nu)\right|_{t=0+}
 =-\bigl(\log_2(1/s)+1/\ln 2\bigr)
       \sum_{z\in\supp\mu}(\nu(z)-\mu(z))=0 .
\]
Coordinates outside the support stay zero. Feasibility is convex, so
any weighted sum concave on the feasible set lies below its initial
tangent along every such segment. This proves the signed assertion.

For SA alone generate only products whose two supports have an
admitted union. This closure stays inside the flag-zero closure and
still forms a subgroup within each region. The same basis construction
gives a consistent law, with mean output $1/2$. Every competitor
satisfies each generated identity surely by induction, since a product
is taken inside a common probability space. The support and derivative
arguments now apply without invoking a Gram matrix.
\end{proof}

\begin{lemma}[Translation of regional laws]\label{lem:translate}
On each raw region the first witness is a translate, under a fixed set of
coordinate flips for that region, of the true computation on
uniform inputs.
\end{lemma}
\begin{proof}
Substitute $P_j=\prod_{i\le j}X_{a_i}$ in a character. The prefix
exponents specify a unique $I$ with these exponents in $L(I,0)$,
by solving backwards from the terminal exponent. The substituted
character has nonzero mean precisely when its input set equals $F(I)$.
Thus the true nonzero characters are the admitted $L(I,0)$ for
arbitrary $I$, all of value one. An admitted one has $|I|<T/3$ or
$|I|>2T/3$ by \lemref{lem:odd}. Complementation preserves $F(I)$ by
even multiplicity, preserves $\partial I$, and flips the terminal
exponent. It therefore replaces a large $I$ by a small one with flag
one. Conversely every small flagged character comes from such a
complement. The Fourier supports agree. On the common subgroup the
ratio of values is a sign homomorphism. Extend a basis as before to
realize it by a fixed bit translation. Fourier inversion proves the
claim.
\end{proof}

\begin{proof}[Proof of the equality assertions in \thmref{thm:entropy}]
Translations preserve entropy. To compare physical gate factors,
write $F_g$ for the set of parents and output of gate $g$ and $k_z$
for the number of factors containing wire $z$. Include isolated inputs.
For either collection of gate laws the Bethe entropy is
\begin{align*}
 H_{\rm B}
 &=\sum_g H(F_g)-\sum_z(k_z-1)H(z)\\
 &=\sum_{i=1}^n H(x_i)
    -\sum_{g\ {\rm binary}} I(U_g;V_g),
\end{align*}
where $I(U;V)=H(U)+H(V)-H(U,V)$ and $U_g,V_g$ are the two
parents. Indeed, each deterministic factor has just its parents'
joint entropy. Expanding that entropy cancels all parent occurrences
against the overcount, leaving the input terms because every other
wire has a unique defining factor. Binary parents in this gadget
are distinct wires, including at the first two-letter step.

For each step, \lemref{lem:translate} flips a fixed subset of the two
argument bits in their joint law. Each of the four AND gates has a
pair of literals as parents, and mutual information is invariant under
these flips. The induced permutation of minterms sends
$m_{ij}$ to $m_{i\xor e,j\xor f}$ for fixed $e,f$. It preserves the
two parity classes or interchanges them, possibly reversing order
within a class. The two OR contributions therefore have the same sum.
At the last AND, $\neg v=u$, so the contribution is $I(u;u)=H(u)$,
unchanged when $u$ is complemented. This accounts for all seven
binary gates per step and proves the equality.
\end{proof}

The comparison gives no optimality statement for Bethe entropy or
for general nonconcave scores. It does not extend the regional
maximality claim to arbitrary observations of only part of a gadget.

\section{The modular circuit}\label{sec:circuit}

We now give a new choice of walk length, bucket size and allowances.
The parameters in this and the next four sections are independent of
those for the running XOR. Write $\Gamma_h=\cyc h$.

\subsection{Walk labels and an ordering inequality}

Fix rationals $\delta,\eta$ and an integer $K$ with
\[
 \eps<\delta<1/2,\qquad \eta>0,\qquad \eps/\delta<1-3\eta,\qquad
 K>2/\eta .
\]
Set $\sigma=1/(10K)$ and $\zeta=1/K^2$. In particular $\zeta<\eta$.
Choose a fixed $t\ge2$ with $(1-\lambda\sigma/2)^{t-1}<\zeta/3$.
Use all $t$-vertex walks of $P$ itself. For a side length $b$ to be
chosen below put
\[
 m=b^2 16^{t-1},\qquad T=tm,\qquad R=t16^{t-1},
\]
and put
\begin{equation}\label{eq:mod-bounds}
 A=\floor{(1-\eta)m},\qquad
 B=\floor{\frac{\min(\sigma,\zeta)m}{10R}},\qquad d=\floor{B/10}.
\end{equation}

Index the slots by $j=1,\ldots,T$ in bucket order. Denote the slot
for the $k$th visit of walk $i$ by $j(i,k)$. For a word
$v\in\Gamma_h^T$ define
\[
  (\partial v)_j=v_{j+1}-v_j\quad(1\le j<T),\qquad
  (Dv)_{i,k}=v_{j(i,k)}-v_{j(i,t)}\quad(1\le k<t).
\]
We count nonzero slots in $v$, nonzero differences in $\partial v$,
and nonzero \emph{whole walk vectors} in $Dv$, writing $|\cdot|$ for
all three support sizes.

\begin{lemma}[Many nonconstant walks]\label{lem:colors}
For every $h\ge2$, if $|\partial v|\le2B$ and each color $c\in\Gamma_h$
occurs at most $(1-\sigma)T$ times in $v$, then
$|Dv|>(1-\zeta)m$.
\end{lemma}
\begin{proof}
Make each bucket constant at its first value, editing at most
$2BR\le\min(\sigma,\zeta)m/5$ slots. After this change each color
class $E$ has vertex density $\alpha\le 1-\sigma/2$, since the
buckets have equal size. Write $P_E=\one_E P\one_E$, with indicators
acting by multiplication. For a unit vector $f$ supported on $E$,
\[
 \ip f{P f}\le|\E f|^2+(1-\lambda)(1-|\E f|^2)
       \le 1-\lambda(1-\alpha)
       \le 1-\lambda\sigma/2
\]
by Cauchy--Schwarz and \lemref{lem:gap}. As $P_E$ is positive
semidefinite, this bounds its norm. The fraction of walks contained
in $E$ is $\ip{\one_E}{P_E^{t-1}\one_E}$, at most
$\alpha(1-\lambda\sigma/2)^{t-1}$. Summing over colors bounds the
monochromatic fraction by $\zeta/3$. Undoing each edit can create
at most one more monochromatic walk. Thus fewer than
$(1/3+1/5)\zeta m$ walks are monochromatic, which proves the assertion.
\end{proof}

\subsection{Moduli and a binary encoder}

Let $N=n^a$ and take the first two primes $p_1<p_2$ strictly greater
than $N$. Define
\begin{equation}\label{eq:code-parameters}
 Q=p_1p_2,\qquad q=Q^{t-1},\qquad
 s=\ceil{\log_2(4nq^2)},\qquad L=Cs,\qquad
 b=\floor{\sqrt{\frac{n}{L16^{t-1}}}},
\end{equation}
where $C$ is a sufficiently large fixed integer specified below.
Both primes are odd and at most $2N^2$ eventually. Indeed, with
$u=N^2$, the product form of $\binom{2u}{u}$ gives the lower bound
$2^u$. For a prime $p$, counting powers of $p$ in the factorials
gives exponent
\[
       \sum_{j\ge1}\bigl(\floor{2u/p^j}-2\floor{u/p^j}\bigr).
\]
Each term is zero or one and terms with $p^j>2u$ vanish. Thus each
prime contributes a factor at most $2u$. If $(N,2N^2]$ contained at most one
prime, we would have
$2^{N^2}\le (2N^2)^{N+1}$, impossible for large $N$. Trial division
suffices for construction in polynomial time for fixed $a$.
Consequently $s,L=\Theta_{\eps,a}(\log n)$,
$mL=n-O_{\eps,a}(\sqrt{nL})$, and $d=\Theta_{\eps,a}(n/\log n)$.

\begin{lemma}[Encoder]\label{lem:encoder}
There is an explicit full-rank $s$-by-$L$ binary matrix $E$ for
which every nonzero word in the row space $\calD$ has weight at
least $\delta L$.
\end{lemma}
\begin{proof}
Choose a rational $\rho\in(0,1)$ close enough to one that
$\theta=(1+\rho)/(2\rho^\delta)<1$. The function defining $\theta$
has value one and derivative $1/2-\delta>0$ at one. Choose $C$ with
$2\theta^C<1$. For independent uniform columns the expected value of
\[
          \sum_{0\ne u\in\F_2^s}\rho^{\wt(u^\top E)-\delta L}
\]
is $(2^s-1)\theta^L<1$, since each nonzero row combination has
independent fair bits. Choose columns successively to minimize the
conditional expectation, breaking ties lexicographically. At each
stage the minimum is at most the previous average. The common factor
$\rho^{-\delta L}$ and the factor from remaining columns can be
discarded in comparisons, leaving exact rational computations with
polynomial bit length. Enumerating all candidate columns and all row
combinations takes $L2^{O(s)}$ arithmetic operations. At the end each
nonzero combination has weight greater than $\delta L$, since even one
term of weight at most $\delta L$ would contribute at least one.
This also proves full rank.
\end{proof}

\subsection{Canonical arithmetic and cancellation}

Assign one disjoint block $x^{(i)}\in\F_2^L$ of primary inputs to
each walk $i$. The remaining inputs are unused. Regard the syndrome
$Ex^{(i)}$ as an unsigned $s$-bit integer $S_i$ with the first row
giving the low bit. Reduce it modulo $q$ to $r_i\in[0,q-1]$ and write
\[
 r_i=\sum_{k=1}^{t-1}z_{i,k}Q^{k-1},\qquad 0\le z_{i,k}<Q .
\]
Thus a label $z_i$ is in $\Gamma_Q^{t-1}$. Every label has a nonempty
preimage, because $2^s\ge q$ and $E$ is onto. Define increments in
walk order by
\begin{equation}\label{eq:increments}
  \Delta_{j(i,k)}(z)=z_{i,k}\quad(k<t),\qquad
  \Delta_{j(i,t)}(z)=-\sum_{k<t}z_{i,k}\quad\text{in }\Gamma_Q.
\end{equation}
The circuit accumulates these increments in bucket order starting at
zero. It accepts when the final canonical residue is nonzero.

\begin{proposition}[Boolean implementation]\label{prop:implementation}
This circuit is explicit, has $O_{\eps,a}(n\log n)$ gates, and
computes zero. The low bit of the first increment of each walk is a
nonaffine function of its block over $\F_2$.
\end{proposition}
\begin{proof}
For any modulus $H=q$ or $Q$, use $w=\ceil{\log_2(H+1)}$ bits and
the unique unsigned representation of each residue in $[0,H-1]$,
including all zeros for zero. Long division scans from the most
significant bit. If the prefix has quotient $c$ and remainder $r$,
then appending $b'\in\{0,1\}$ gives the trial value
$u=2r+b'<2H$. Form it in $w+1$ bits. With $e=\one_{\{u\ge H\}}$
the new quotient is $2c+e$ and the new remainder is $u-eH$.
This proves the invariant by induction and keeps the comparison as a
quotient bit. Divide by $q$ once and then divide the remainder by $Q$
repeatedly, taking successive remainders as the digits. A widened sum
of two canonical residues is also below $2H$ and needs at most one
subtraction. To negate the reduced sum $r$ in the last increment use
\[
            0\longmapsto0,\qquad r\longmapsto Q-r\quad(0<r<Q).
\]
In particular, zero is never represented by $Q$. OR of the bits on
the final bus detects exactly a nonzero residue. Each walk contributes
sum zero by \eqref{eq:increments}, and addition is commutative.
Therefore every true computation ends at zero.

For the gate cost, two-input XOR is $(u\lor v)\land\neg(u\land v)$.
A binary full adder uses two such XORs and the carry
$(u\land v)\lor((u\xor v)\land c)$ for incoming carry $c$.
Complementing a subtrahend and adding one implements subtraction,
with the final carry testing absence of a borrow. A bit selector uses
two ANDs, one OR and a shared negation. Hence a ripple calculation,
comparison and selection cost $O(L)$ per widened round. Computing
the syndrome costs $O(sL)$ gates per walk, and the divisions, digit
sums, negation and all $t$ state updates use $O_t(L)$ rounds per walk.
The final test costs $O(L)$. The total is $O_t(mL^2+L)$ as claimed.
The explicit enumerations and this fixed gate construction take
polynomial time for the fixed parameters.

Finally $0,1,q-1,q$ are distinct $s$-bit strings forming an affine
plane, since $q$ is odd and $(q-1)\xor 1=q$ in bitwise notation.
The first digits are $0,1,Q-1,0$ and their low bits are $0,1,0,0$.
Their binary sum violates the identity for an affine function on a
plane. A linear right inverse of the surjective encoder transfers
this plane to the input block. Nonlinearity is internal to the
increments. The output function is constant.
\end{proof}

\section{Transport of modular characters}\label{sec:transport}

The next combinatorial argument works at every order $h\ge2$. Use
labels $z_i\in\Gamma_h^{t-1}$ and an interior state vector
$p=(P_1,\ldots,P_{T-1})\in\Gamma_h^{T-1}$. Set $P_0=0$ and fix
the \emph{false terminal} $P_T=1$.
The formal step equations are
\[
            P_{j-1}+\Delta_j(z)-P_j=0\qquad (1\le j\le T)
\]
using \eqref{eq:increments} at order $h$. For an index
$\alpha=(u,w)$ write $[\alpha,x]=u\cdot z+w\cdot p$ for
$x=(z,p)$ in the raw product group. The pairing is in $\Gamma_h$.
A raw region comprises at most $A$ whole labels and $B$ interior
states. An index is admitted when $|u|\le A$ and $|w|\le B$, counting
label vectors as units. Weighting the left sides of the step equations
by a word $v$ and summing gives
\begin{equation}\label{eq:weighted}
       [g(v),x]-v_T,\qquad g(v)=(Dv,\partial v).
\end{equation}
This explains both the orientation of $\partial v$ and the sign of
the terminal phase.

\subsection{Paths and short shifts}

Call $v$ short if $|v|<\sigma T$. On the admitted indices join
$\alpha$ to $\alpha+g(v)$ whenever $v$ is short and both endpoints
are admitted. The reverse edge uses $-v$. A path has cumulative
word equal to the sum of its oriented edge words. It need not have
bounded length.

\begin{lemma}[Path bound]\label{lem:path}
Every initial segment of every path has cumulative word of support
less than $T/3$. Each loop has zero cumulative word, and each
component contains at most one pure index $(u,0)$. If the difference
of two connected indices is admitted, it is $g(v)$ for a unique
short word $v$.
\end{lemma}
\begin{proof}
Let the starting index be $(u_0,w_0)$, and write $v^{(r)}$ for the
cumulative word through edge $r$, starting with zero. Its support
size changes by less than $\sigma T$ at a step. If it ever reaches
$T/3$, it first passes the thresholds $2i\sigma T$ for
$i=1,\ldots,K$, since $2K\sigma=1/5$. At the first index with
size at least the $i$th threshold write the word as $v^i$. Then
\[
        2i\sigma T\le |v^i|<(2i+1)\sigma T .
\]
These first indices are distinct and ordered. For $i<j$,
\[
   \sigma T<|v^j-v^i|<T/2,\qquad
   |\partial(v^j-v^i)|\le2B .
\]
The lower bound follows by subtracting support sizes, the upper by
adding them, and the boundary bound by subtracting admitted endpoints.
The zero color and every nonzero color occur at most $(1-\sigma)T$
times in the difference. Thus \lemref{lem:colors} says that $Dv^i$
and $Dv^j$ agree on fewer than $\zeta m$ walks.

At the $i$th endpoint $u_0+Dv^i$ has at most $A$ nonzero blocks.
The sets $E_i=\{k:(Dv^i)_k=-(u_0)_k\}$ each have at least $\eta m$
members and their pairwise intersections have size below $\zeta m$.
The first two inclusion-exclusion terms give
\[
       \left|\bigcup_i E_i\right|
          \ge\left(K\eta-\binom K2\zeta\right)m>m ,
\]
a contradiction. This proves the path bound.

For a loop or a path between pure indices the cumulative word has
zero boundary, so it is constant and hence zero by the bound. For
any connected pair with admitted difference, the cumulative word
$v$ has $|Dv|\le A$ and $|\partial v|\le B$. If $|v|\ge\sigma T$,
the bound $|v|<T/3$ permits another application of
\lemref{lem:colors}, contradicting $A<(1-\zeta)m$. It is therefore
short. Two choices give a loop by reversing one path, so they agree.
\end{proof}

For a region $U$ let $\calS_U$ consist of the shifts $g(v)$ supported
in $U$ with $v$ short. Define $\ell_U(g(v))=v_T\in\Gamma_h$.
This is well defined by \lemref{lem:path}, applied at zero. The set
$\calS_U$ is a subgroup and $\ell_U$ a homomorphism. Indeed the path
from zero via one shift to the sum of two stays in $U$. Its endpoint
is admitted, so the cumulative word is short, and the terminal
values add. Negation gives inverses. Within the frequency group of
$U$, the intersections with transport components are precisely cosets
of $\calS_U$, again by \lemref{lem:path}. Define the compatible points
\begin{equation}\label{eq:support}
 \calW_U=\{x\text{ on }U:[s,x]=\ell_U(s)\text{ for all }s\in\calS_U\}.
\end{equation}
Here support of a shift refers to its frequency coordinates. Its
defining word need not be contained in any particular set of slots.

\subsection{Pure moments and the cost of bias}

For the relaxation take $h=Q$ and $\xi=\exp(2\pi i/Q)$.
Write $\chi_\alpha(x)=\xi^{[\alpha,x]}$. Let $\pi$ be the law of
the digit vector of a uniform $s$-bit integer reduced modulo $q$.
Define $m_\alpha$ on admitted indices by prescribing
\[
      m_{(u,0)}=\E_{\pi^{\otimes m}}\chi_{(u,0)},\qquad
      m_{\alpha+g(v)}=\xi^{v_T}m_\alpha
                   \quad\text{on every edge}.
\]
Set moments on components without pure indices to zero.
\lemref{lem:path} proves consistency. Negation of all indices and words
shows $m_{-\alpha}=\overline{m_\alpha}$, and $m_0=1$.
Extending these values linearly defines the raw functional on the
span of admitted characters.

There are $q$ possible labels per walk. Each has probability differing
from $1/q$ by at most $2^{-s}$, since the numbers of preimages among
$2^s$ consecutive integers differ by at most one. Every nonconstant
one-label Fourier moment has modulus at most $q/2^s$, by subtracting
the uniform law, whose moment is zero by character orthogonality.
Independence and \eqref{eq:code-parameters} give
\begin{equation}\label{eq:bias}
 \sum_{\substack{u\ne0\\ |u|\le A}} |m_{(u,0)}|
 \le (1+q^2/2^s)^m-1
 \le \exp(m/(4n))-1<1 .
\end{equation}
The product bound also counts the frequencies with $|u|>A$.
The only moments of modulus one are consequently in the component
of zero.

\begin{lemma}[Compression and exact support]\label{lem:compress}
Let $\alpha_1,\ldots,\alpha_l$ be any list of indices for which
every pair difference is admitted. The Hermitian matrix
\[
                G_{ij}=m_{\alpha_j-\alpha_i}
\]
is positive semidefinite. More precisely, $G=C^*HC$ for a strictly
diagonally dominant positive definite principal matrix $H$ and a
matrix $C$ with one unit-modulus entry in each column and all other
entries zero. On every raw region $U$ the moments give a probability
law of support exactly $\calW_U$, and these laws agree on overlaps.
\end{lemma}
\begin{proof}
If $\alpha_k-\alpha_j$ lies in the zero component, it equals $g(v)$
for a short word. For every $i$ both differences from $\alpha_i$ are
admitted, so the same edge gives $G_{ik}=\xi^{v_T}G_{ij}$. Conversely,
if two columns are proportional, comparing both diagonal positions
and using Hermitian symmetry shows that their ratio has modulus one
and $|G_{jk}|=1$. By \eqref{eq:bias} this puts their difference in
the zero component.

Choose one column $r$ per proportionality class and retain the
matching rows to form the principal matrix $H$. If column $j$ is
$c_j$ times its representative $r(j)$, put $C_{r(j),j}=c_j$ with
all other entries zero. Hermitian symmetry applied to the corresponding
row gives
\[
           G_{ij}=\overline{c_i}H_{r(i),r(j)}c_j,\qquad G=C^*HC .
\]
In a fixed row $i$, suppose two differences
$\alpha_j-\alpha_i,\alpha_k-\alpha_i$ belong to the same component.
Their difference is admitted by the hypothesis on the list. By
\lemref{lem:path} it is a short shift, hence the columns are proportional.
In a representative row of $H$ each nonzero off-diagonal entry
therefore comes from a different nonconstant pure index. Its absolute
row sum off the diagonal is less than one by \eqref{eq:bias}. For
every vector $z$,
\[
   z^*Hz\ \ge\ \sum_i\left(1-\sum_{j\ne i}|H_{ij}|\right)|z_i|^2
\]
by $2|z_i z_j|\le|z_i|^2+|z_j|^2$. Thus $H\succ0$ and $G\succeq0$.

On $U$ take the list of all its frequencies. The geometric sum in
each cyclic coordinate yields the point indicator
\[
      I_x(y)=\frac{1}{|\Omega_U|}
          \sum_\alpha \overline{\chi_\alpha(x)}\chi_\alpha(y),
\]
where $\Omega_U$ is the full assignment group on $U$. Since
$I_x=|I_x|^2$, its functional value is the nonnegative quadratic
form of $G$ on this coefficient vector. These values sum to one and
give the prescribed moments by Fourier inversion. Restrictions agree,
since all moments on the intersection agree.

Every supported point satisfies \eqref{eq:support}, as each
$\xi^{-\ell_U(s)}\chi_s$ has unit modulus and expectation one.
Conversely let $x\in\calW_U$. Within a class with representative
frequency $\alpha_r$, we have
$\chi_{\alpha_j}(x)=c_j\chi_{\alpha_r}(x)$ by the short shift
relation. Multiplication of the indicator coefficient vector by $C$
therefore adds copies of
$\overline{\chi_{\alpha_r}(x)}/|\Omega_U|$ without cancellation in
each class. The packed vector is nonzero. Strict positivity of $H$
gives $I_x$ positive mass. This proves exact support.
\end{proof}

In particular, for any step whose label and interior endpoints are
included, the word supported on that single slot with value one is
short for large $n$. Equations \eqref{eq:weighted} and
\eqref{eq:support} force the step pointwise. The same observation
holds at both ends with the specified boundary states.

\section{Lifting the modular moments to bits}\label{sec:lift}

We use the following slack throughout. For any fixed constant $c_0$,
for all sufficiently large $n$,
\begin{equation}\label{eq:slack}
 \frac{\eps n}{\delta L}+2d+c_0<A,\qquad
 4d+c_0<B,\qquad d\le\dx .
\end{equation}
Indeed $n/L=(1+o(1))m$, $\eps/\delta<1-3\eta$ and
$2d\le\zeta m/(50R)<\eta m$. Also $B\to\infty$, $d\le B/10$
and $d=o(n)$. In particular the inequalities hold with room for
a fixed number of extra wires and even for a further pattern of
$d$ bits.

\subsection{Consistent Boolean laws}

Given a label $z_i$, choose uniformly an $s$-bit syndrome reducing
to it, then choose a uniform $x^{(i)}$ in that syndrome's fiber under
$E$. Denote this conditional law by $\kappa_{z_i}$. All fibers have
the same size $2^{L-s}$ by full rank. Hence mixing against $\pi$
restores a uniform block, with positive mass for every preimage of a
given label in the conditional law.

A raw label and its block supply all syndrome, division, digit and
increment wires belonging to that walk. A prefix bus is read directly
as the canonical bits of its state. Evaluate the other gates of an
update by its Boolean computation on the block and the preceding
state. Whenever a wire of this update is queried we may include both
endpoints of the step. Give each bus a distinct set of output wires
using copies if necessary. The final test uses the terminal state.
Thus every gate can be read using at most one block and at most two
interior states, and on a region including its step data these
readouts satisfy its equation. This follows from the singleton
identity after \lemref{lem:compress}, including for the defining
gate of a bus bit. This convention defines Boolean functions even on
incompatible raw points, where we impose no gate identities.

\begin{lemma}[Uniform projection of a fiber]\label{lem:fiber}
On a fixed syndrome fiber every set of fewer than $\delta L$ block
bits is uniformly distributed. For binary frequencies $f,g$ the
mean of $(-1)^{(f+g)\cdot x^{(i)}}$ on a fiber is zero unless
$f+g\in\calD$. In that case it depends only on the syndrome.
\end{lemma}
\begin{proof}
The orthogonal complement of $\ker E$ equals $\calD$ by inclusion
and dimension. For $f+g$ outside it there is a kernel vector with
dot product one. Translation by that vector permutes the fiber and
reverses the sign. If $f+g=E^\top u$ the sign is $(-1)^{u\cdot Ex^{(i)}}$.
Every nonconstant character on fewer than $\delta L$ bits is outside
$\calD$ by \lemref{lem:encoder}. Expanding the pattern indicators in
these characters proves the uniformity assertion.
\end{proof}

For a query of at most $\dx$ inputs and $d$ gates, include every
gate's block and adjacent states. Outside those blocks include each
block with at least $\delta L$ queried input bits. At most
$d+\dx/(\delta L)$ labels and $2d$ states are needed. Take their
raw law, sample blocks independently conditional on their labels by
$\kappa$, and evaluate the wires. In every other block use independent
fair queried bits. Any leftover bits are also independently fair.

These are consistent laws. On shrinking a query the raw marginals
agree, and discarding a block that still has a few bits queried
leaves independent fair bits by \lemref{lem:fiber}, even conditional
on all the retained raw data. Equivalently one may include any
additional whole blocks and states that fit the allowances, without
changing a marginal. On a query of inputs alone the included labels
have product law $\pi$ by the pure moments and Fourier inversion.
The mixture identity for $\kappa$ then gives exactly independent
uniform inputs. By \eqref{eq:slack} a query can be enlarged to verify
a gate equation together with any allowed multiplier. Every supported
assignment in the enlarged query satisfies the included equations,
and the canonical terminal one makes $\out=1$. This proves the SA and bounded-span
claims and defines $\PE$ by the law of each monomial.

\subsection{Positivity for mixed squares}

A polynomial of small bidegree can have monomials involving many
different blocks in aggregate. We need a common positive form for
all pairs, even if no one raw region accommodates the polynomial.

\begin{lemma}[Minimum-weight lift]\label{lem:lift}
The preceding Boolean functional satisfies $\PE[|f|^2]\ge0$ for
every complex polynomial $f$ of bidegree at most
$(\floor{\dx/2},\floor{d/2})$.
\end{lemma}
\begin{proof}
First fix all leftover bits, using the same choice throughout $f$.
Substitute the local readouts monomial by monomial. Expand in the
binary characters of block bits, with coefficients depending on the
states. A term $a$ has the form
\[
              h_a(p)\prod_{i=1}^m(-1)^{f_{a,i}\cdot x^{(i)}} .
\]
Keep track of the gate blocks $J_a$ of its original monomial, even if
some gates disappeared in expansion. Then $|J_a|\le\floor{d/2}$,
$h_a$ uses at most $2\floor{d/2}$ states, and
\[
              \sum_{i\notin J_a}\wt(f_{a,i})\le\floor{\dx/2}.
\]
Indeed outside gate blocks the expansion comes solely from the
explicit input factors of the monomial. These are finite algebraic
expansions of functions. We average products of pairs of terms
before drawing any conclusion about single frequencies.

Partition the terms by the tuple of cosets
$(f_{a,i}+\calD)_{i=1}^m$. A conjugated pair from different tuples has
zero expectation by \lemref{lem:fiber}. In a block sampled only
through fewer than $\delta L$ queried bits, the fair projection
itself kills any nontrivial product character. Thus no joint law of
all the labels is needed. Within a tuple choose a common minimum-weight
representative $r_i$ in each coset, breaking ties lexicographically.
Multiply each term by the same binary character of frequencies $r_i$.
This preserves every conjugated pair product. All new frequencies
$f_{a,i}+r_i$ lie in $\calD$, and so the translated terms are functions
of syndromes and states.

Consider any two terms $a,b$ of this tuple, allowing $a=b$. Outside
$J_a\cup J_b$, if $f_{a,i}\ne r_i$, then
\begin{equation}\label{eq:charge}
 \delta L\le\wt(f_{a,i}+r_i)\le\wt(f_{a,i})+\wt(r_i)
                            \le\wt(f_{a,i})+\wt(f_{b,i}).
\end{equation}
The same bound holds with $a,b$ interchanged. Thus the \emph{union}
of their translated syndrome supports outside the gate blocks costs
at most $\dx/(\delta L)$ blocks. Together with the gate blocks the
pair uses at most $\dx/(\delta L)+d$ labels and $2d$ states.

For the original pair of monomials, keep every nongate block with at
least $\delta L$ distinct queried bits. For any additional nongate
block with a translated frequency, \eqref{eq:charge} charges at
least $\delta L$ input occurrences in the same two monomials. These
two disjoint groups together cost at most $\dx/(\delta L)$ blocks.
Thus their simultaneous inclusion fits \eqref{eq:slack}, even when
the pair repeats a bit. This justifies the conditional evaluation of
each translated pair under the original laws.

For each block choose a random table that assigns to each possible
label a uniform compatible syndrome. Take independent choices across
blocks and use the \emph{same} table for all terms of the tuple.
For fixed tables the translated terms are functions of labels and
states. Expand each in cyclic characters on its own coordinates.
Every pair difference among all resulting indices is admitted by the
union bound just proved. For coefficients $c_\alpha$ of this list,
the form
\[
         \sum_{\alpha,\beta}\overline{c_\alpha}c_\beta
                     m_{\beta-\alpha}
\]
is nonnegative by \lemref{lem:compress}. Averaging over the common
tables reproduces the conditional syndrome law in every pair, even
when both terms use the same block. The kernel randomness has already
canceled within each tuple. Sum over tuples and average the leftover
bits to obtain precisely $\PE[|f|^2]$.
\end{proof}

\begin{proof}[Proof of the relaxation part of \thmref{thm:mod}]
Proposition~\ref{prop:implementation} gives the circuit and its size.
The laws above prove uniformity, local feasibility and the output pin,
and \lemref{lem:lift} gives common SoS positivity. The parameter
calculation following \eqref{eq:code-parameters} gives the claimed
degree. We prove the PC assertion next.
\end{proof}

\section{Polynomial calculus in every prime characteristic}\label{sec:pc}

We first construct a PC invariant over $\Gamma_M$ for every
$M\ge2$ with $\gcd(M,Q)=1$. To reuse the argument at the two exceptional
primes, we work at a general order $h\ge2$ coprime to $M$, initially
$h=Q$. Only the combinatorial components and \eqref{eq:support}
are needed for this argument. In particular, there is no reduction
of a real probability modulo $M$.

\subsection{Fourier inversion and the regional kernel}

\begin{lemma}[Coefficients for Fourier inversion]\label{lem:ring}
There is a commutative extension ring $\calR$ containing $\Gamma_M$
and a unit $\xi$ with $\xi^h=1$ such that
\[
           \sum_{k=0}^{h-1}\xi^{jk}=0 \quad(j\ne0\bmod h).
\]
The character table on any finite product of copies of $\Gamma_h$
has the usual Fourier inverse over $\calR$.
\end{lemma}
\begin{proof}
Let $\Phi_h(X)$ be the monic polynomial of the primitive complex
$h$th roots of unity. From $X^h-1=\prod_{r\mid h}\Phi_r(X)$ it has
integer coefficients by induction. Indeed monic division by the
product of the proper-divisor factors takes place over $\Z$, and the
remainder vanishes over $\C$. Use
\[
         \calR=\Gamma_M[X]/(\Phi_h(X)),\qquad \xi=X\bmod\Phi_h .
\]
Division by a monic polynomial of positive degree gives unique
remainders even over a ring with zero divisors, so constants embed
and $1\ne0$. For $0<j<h$, the polynomial
$\sum_{k=0}^{h-1}X^{jk}$ vanishes at every primitive $h$th root.
The same monic division shows divisibility by $\Phi_h$ over $\Z$,
which gives the stated identity in $\calR$. Also $\xi^h=1$ and $h$
is a unit by Bezout's identity. For $r$ coordinates, multiply the
geometric sums in the coordinates. The tables with entries
$\xi^{[\alpha,x]}$ and $h^{-r}\xi^{-[\alpha,x]}$, with reversed
indices, are inverses. This proof never divides by an arbitrary
difference of roots in the residue ring.
\end{proof}

Write $\chi_\alpha(x)=\xi^{[\alpha,x]}$ with the new coefficients.
Take the free $\calR$-module on transport components of admitted
indices. Choose a base point in each component, choosing zero in
its own component. Define the projection $\Pi$ on the admitted
Fourier span by sending a base character to its basis vector and
imposing
\begin{equation}\label{eq:project}
    \Pi\chi_{\alpha+g(v)}=\xi^{v_T}\Pi\chi_\alpha
                    \quad\text{for each edge}.
\end{equation}
By \lemref{lem:path} every loop has trivial phase. Thus the projection
is well defined, all scalar phases are units, and $\Pi(1)\ne0$.

\begin{lemma}[Regional kernel]\label{lem:kernel}
For a function $f$ on an admitted raw region $U$ with values in
$\calR$,
\[
        \Pi f=0\quad\Longleftrightarrow\quad
             f(x)=0\quad\text{for all } x\in\calW_U .
\]
\end{lemma}
\begin{proof}
Put $\calS=\calS_U$ and $\ell=\ell_U$. The order of $\calS$ divides
a power of $h$ and hence is a unit in $\calR$. The function
\[
        K_U(x)=|\calS|^{-1}\sum_{s\in\calS}
                       \xi^{-\ell(s)}\chi_s(x)
\]
is the indicator of $\calW_U$. Indeed, for each $x$, the map
$s\mapsto[s,x]-\ell(s)$ is a homomorphism to $\Gamma_h$. A trivial
image gives one. A nontrivial image has some order $r>1$ dividing
$h$ and is generated by $h/r$. Its elements occur equally often.
The sum of $\xi^{k h/r}$ over $0\le k<r$ vanishes, since repeating
it $h/r$ times gives the sum in \lemref{lem:ring} and $h/r$ is a unit.

Write $f=\sum_\alpha c_\alpha\chi_\alpha$ on this region. For a
coset $\alpha_0+\calS$ the coefficient of $\chi_{\alpha_0}$ in
$K_U f$ is
\[
         |\calS|^{-1}\sum_{s\in\calS}
                            c_{\alpha_0+s}\xi^{\ell(s)} .
\]
All coefficients in the same coset are unit multiples of this sum,
and distinct cosets have disjoint spectra. By \lemref{lem:path} these
cosets are exactly the regional component classes. By
\eqref{eq:project} the same sums, up to unit factors, are the
coefficients in $\Pi f$. Fourier inversion now gives
$\Pi f=0$ exactly when $K_U f$ is identically zero. This is the
asserted equivalence.
\end{proof}

\subsection{Substitution and multiplication}

Use an injective additive map $\iota:\Gamma_h\longrightarrow\Gamma_Q$
and terminal $\iota(1)\ne0$. For $h=Q$ we use the identity. At every
walk choose an arbitrary section assigning to each label in
$\Gamma_h^{t-1}$ a block of input bits whose actual digits are its
coordinatewise image under $\iota$. Such blocks exist by surjectivity
in \secref{sec:circuit}. Fix unused bits arbitrarily. Read raw states
as the canonical bits of their images, and compute all other bits
by the local rule of \secref{sec:lift}. Denote substitution by $S$.
It takes each physical bit to a Boolean function of at most one label
and two states. It respects products and Boolean reduction as an
identity of functions on the full raw product. We project only when
the resulting spectrum is admitted.

\begin{lemma}[PC invariant]\label{lem:pc}
For every such choice of sections and unused bits, every line $f$
of a degree-$d$ PC derivation has $\Pi(Sf)=0$, provided this holds
for each imported axiom. In particular the original system with the
output pin has no such refutation.
\end{lemma}
\begin{proof}
The substituted spectrum of a degree-$d$ monomial uses at most $d$
labels and $2d$ states, hence consists of admitted indices. Each
original axiom has a constant-size region including all step data
needed for its evaluation. On $\calW_U$ the singleton identities
hold in $\Gamma_h$, and addition and negation commute with $\iota$.
All gates then evaluate correctly and the terminal test accepts.
Boolean equations hold everywhere. Thus every original axiom has
zero projection by \lemref{lem:kernel}. Linearity handles combinations.

For the multiplication rule, write the spectrum of $Sf$ as a sum
of terms $c_\alpha\chi_\alpha$ and group them by component. If the
projection vanishes, choose in each nonempty group a representative
$\beta$ among its terms. For every other term there is a short word
$v_\alpha$ with $\alpha-\beta=g(v_\alpha)$, since differences use
at most $2d$ labels and $4d$ states and \eqref{eq:slack} applies.
The group sum is exactly
\[
     \sum_{\alpha\ne\beta} c_\alpha
           \bigl(\chi_\alpha-\xi^{(v_\alpha)_T}\chi_\beta\bigr).
\]
Indeed the coefficient of $\chi_\beta$ is forced by the vanishing
component sum, since its phase is a unit. Multiplication by any
Fourier term of a substituted variable translates both indices by
the same frequency. The translated indices are admitted, using at
most $d+1$ labels and $2d+2$ states. Their difference still has the
same short word. Equation \eqref{eq:project} therefore cancels the
translated pair. Summing proves the multiplication rule. This argument
works even before immediate multilinearization, which leaves the
substituted Boolean functions unchanged. Induction on the lines
proves the invariant, and $\Pi(1)\ne0$ excludes a refutation.
\end{proof}

\begin{proof}[Completion of the proof of \thmref{thm:mod}]
For a prime $p\nmid Q$ use $M=p$, $h=Q$ and the identity embedding.
For $p\mid Q$ use $M=p$, $h=Q/p$ and
\[
                 \iota(j)=pj\bmod Q .
\]
This map is well defined since $ph=Q$ and injective since
$Q\mid p(j-k)$ implies $h\mid j-k$. It is additive and sends the
terminal to the nonzero residue $p$. As the two primes are distinct,
$h$ is coprime to $p$. The path proof applies at this order and
\lemref{lem:ring} gives the required coefficient extension. Choose
preimages of the embedded digits separately in each block and apply
\lemref{lem:pc}. The asserted physical equation is $\out=1$, which
only requires a nonzero terminal. No circuit or degree parameter
depends on the prime being tested.
\end{proof}

\section{Exchanging forbidden patterns}\label{sec:exchange}

Here the participants are the relaxation of Definition~\ref{def:common}
at $(\dx,d)$ and the calculi of Definition~\ref{def:pc} at degree $d$
over $\Gamma_M$, $2\le M\le n^a$. They start with the same equations,
including the output pin. The relaxation also imposes uniformity.
All these moduli are coprime to $Q$, so throughout this section we
use order $h=Q$, identity embedding and terminal one.

\begin{definition}[Legal exchange]\label{def:exchange}
A message is the equation $I_\tau=0$ on a duplicate-free list of at
most $d$ physical bits, addressed to one or more participants.
\begin{itemize}
\item A calculus may send it if it has derived the indicator equation
with its current axioms and imports in degree at most $d$.
\item The relaxation may send it if \emph{every} feasible law in that
relaxation, with all its imports so far, assigns mass zero to $\tau$.
\end{itemize}
Each recipient admits the equation only under its own degree rules,
including \eqref{eq:span} for the relaxation. Each message may depend
on the full transcript so far.
\end{definition}

A zero under one chosen law does not certify a relaxation export.
Nor is infeasibility after pinning a pattern while retaining all
uniformity constraints such a certificate. For example, either pin on
one uniform input contradicts uniformity even though both bit values
have positive mass.

\begin{lemma}[Support under sections]\label{lem:sections}
For a set $J$ of at most $d$ physical bits, include in $U$ every
block touched by any of these bits and the adjacent states for their
gates. The support of the fixed Boolean law on $J$ from
\secref{sec:lift} consists exactly of the values on $J$ obtained by
taking $x\in\calW_U$ and making arbitrary choices of sections and
unused bits in the substitution $S$.
\end{lemma}
\begin{proof}
The region uses at most $d$ labels and $2d$ states, so it fits.
The extension property of the Boolean laws lets us include every
touched block, even for one input bit. By \lemref{lem:compress} the
raw law is positive exactly on $\calW_U$. At each such point every
compatible block has positive conditional probability, independently
across blocks, and unused queried bits are fair. Hence every section
choice there gives a positive pattern. Conversely, a positive pattern
comes from some such point and choices of compatible blocks. For each
block extend that one prescribed choice arbitrarily to a section on
the remaining labels. This realizes the pattern.
\end{proof}

\begin{proof}[Proof of \thmref{thm:exchange}]
Maintain two assertions after every message. The fixed Boolean
witness remains feasible, and for every participating modulus and
every section choice all imported equations in that calculus have zero
projection. They hold initially by \thmref{thm:mod} and the absence
of imports.

If a calculus sends an equation, \lemref{lem:pc} gives zero projection
for every choice of sections. On the region of \lemref{lem:sections},
\lemref{lem:kernel} then gives pointwise vanishing. As the indicator
is zero or one and constants embed, its pattern is absent from the
fixed Boolean support. If the sender is the relaxation, its universal
exclusion implies the same absence by feasibility of the fixed witness.

For any receiving calculus the reverse implication in
\lemref{lem:sections} and \lemref{lem:kernel} give zero projection
for every section. For a receiving relaxation the fixed law gives
zero mass to the pattern. Every required product with a multiplier
therefore vanishes as well. In detail, take the multiplier's local
construction and include the pattern bits and all their blocks and
states. This uses at most $\dx/(\delta L)+2d+O(1)$ labels and
$4d+O(1)$ states, within \eqref{eq:slack}. Its marginal on the
pattern is the fixed law by consistency. Hence the indicator is
zero surely on this enlarged query, which proves \eqref{eq:span}
for the import. The Gram condition has not changed.

Induction now preserves both assertions for every finite transcript.
In particular no calculus can derive one. This also excludes a
contradiction at any finite stage of an unbounded sequence of exchanges.
The exceptional characteristics dividing $Q$ are outside this network.
\end{proof}

\section{Degrees, input lengths and cost}\label{sec:cost}

All estimates hold at the original input length. For each fixed
$\eps$ and, in the modular family, $a$, the constants for the walks
and the encoder are fixed before $n$ grows. Rounding the side length
leaves unused uniform bits and loses $o(n)$ used inputs. The proofs
of expansion, slack, size and degree work for every $n$ beyond the
maximum of finitely many thresholds. The PC argument is uniform in
the prime, including primes depending on $n$. There is no intersection
of two independent infinitely-often sets of lengths.

For each fixed $k>1$ the two sizes are eventually at most $n^k$.
To pad to $\floor{n^k}$ gates, append copies $y\lor y$ of the final
bit. Substituting the old output for each copy preserves degrees,
consistency and positivity and makes its gate polynomial a Boolean
identity. It preserves the PC argument since a copy has the same
substitution as the old output. The entropy comparison concerns the
specified unpadded XOR gadget.

\paragraph{Counting tests.}
Write $N_b(s,j)=\sum_{i=0}^j\binom si b^i$, with $b=1$ for
multilinear monomials and $b=2$ for listed patterns. A total-degree
count is $N_b(n+S,D)$, and a bidegree count is
$N_b(n,\dx)N_b(S,\dy)$. For a cost model of the form
$N^r\operatorname{poly}(n)$ with fixed $r>0$, the condition for a
superpolynomial saving over $2^n$ in this expression is
$n-r\log_2 N=\omega(\log n)$. This is a calibration of the count,
without a solver-independent running-time claim or an assumption
of polynomial-time exact feasibility for arbitrary semidefinite
programs.

For clarity let $H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$. Whenever $j$ is at or before the mode of the summands,
$N_b(s,j)$ lies between its last summand and $(j+1)$ times that
summand, by taking successive ratios. Stirling's formula therefore gives
\[
 \log_2 N_b(s,j)=sH_2(j/s)+j\log_2 b+O(\log(s+1))
\]
in the ranges below. For $j=o(s)$, the entropy term equals
$j\log_2(s/j)+O(j)$. With $S=\floor{n^k}$ and $k>1$, this yields
\begin{align*}
 \frac{\log_2 N_b(n+S,D)}n
   &= c(k-1)/k+o(1)
          &&\text{if } D\sim cn/(k\log_2 n),\\
 \frac{\log_2(N_b(n,\dx)N_b(S,\dy))}n
   &= H_2(\eps)+\eps\log_2 b+c(k-1)+o(1)
          &&\text{if } \dy\sim cn/\log_2 n .
\end{align*}
Indeed $\log_2(S/\dy)=(k-1)\log_2 n+O(\log\log n)$ and the same
estimate holds for $(n+S)/D$. For $k=1$ the gate contribution in
the second display is $o(1)$. With $S=n$ and $D\sim \theta n$
for small fixed $\theta>0$, the total-degree expression is instead
$2H_2(\theta/2)+\theta\log_2 b+o(1)$.

In particular, first fix $k>1$ and the cost exponent $r$. Choose
$c>0$ small enough that $rc<1$ and
$D=\floor{cn/(k\log_2 n)}$ fits both degree bounds eventually.
Even the crude pattern count
$(D+1)(2(n+\floor{n^k}))^D$ has base-two logarithm at most
$cn+o(n)$. This conclusion concerns total degree. At full bidegree
the input patterns alone have normalized logarithm
$H_2(\eps)+\eps+o(1)$, exceeding one for $\eps=0.4$.

\paragraph{Proved limitation.}
The lower bounds concern the stated tests and proof rules. Counting
the XOR multiplicities or summing the decoded modular increments
directly certifies cancellation. We make no lower-bound claim for
unrestricted preprocessing, arbitrary exchanges of polynomial
consequences, or unrestricted proof systems. In particular these
circuits compute a function with a constant-size implementation.
The results do not establish $\mathsf{NEXP}\not\subseteq\mathsf{P/poly}$
or give one fixed language requiring superpolynomial circuit size.

\section{Machine Verification and Scope}\label{sec:lean}

The accompanying Lean 4.36.0 development checks finite parts of the
proofs. It comprises 16 modules and 234 named theorems. The axiom
audit covers 242 declarations, including eight constructions. The
snapshot uses Lean's \decl{Init} and local modules, with no Mathlib
dependency and zero \decl{sorry} proofs. The only foundational axioms
reported are \decl{propext}, \decl{Classical.choice} and
\decl{Quot.sound}. The recorded verification includes the command
\begin{center}
\verb|lake env leanchecker --fresh UniformMarginalSoSPC|
\end{center}
The public package supplies the audit, reproduction instructions and
\decl{Lean4/TheoremMap.md}. The correspondence below distinguishes
a finite implication from the construction of data satisfying its
hypotheses.

\subsection{Finite statements checked}

\begingroup
\raggedright
\setlength{\parskip}{2pt}
\renewcommand{\decl}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\mapentry}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
All names are relative to \decl{UniformMarginalSoSPC}. Each namespace
applies to the group of declarations that follows it.

\mapentry{\thmref{thm:xor}.}
In \decl{Linear}, the declarations \decl{gadget_xor},
\decl{exact_gate_count}, \decl{chain_parity} and
\decl{Schedule.running_xor_unsat} check the gadget and the computation.
The formal first prefix is indexed by zero. In \decl{Linear.Schedule},
\decl{first_distinct}, \decl{step_encoding}, \decl{encode_product},
\decl{no_boundary} and \decl{boundary_flag_unique} check the
representation. Given the selection inequality \decl{Schedule.Expands}
in \decl{Linear}, the declarations in \decl{Linear.Schedule} named
\decl{small_product}, \decl{certificate}, \decl{witness},
\decl{uniform_inputs}, \decl{output_one} and \decl{output_half}
cover \lemref{lem:closures}.

For \lemref{lem:xor-gram}, \decl{Linear.System.block_gram} and
\decl{Linear.System.gram_psd} prove the signed block decomposition
and positivity. In \decl{Linear}, \decl{Schedule.running_gram_psd},
\decl{sa_normalized}, \decl{sa_nonnegative}, \decl{sa_consistency},
\decl{local_support}, \decl{boolean_inversion}, \decl{local_moments}
and \decl{local_consistency} give the raw implications. In
\decl{Linear.Schedule}, \decl{uniform_subcube},
\decl{step_on_support}, \decl{first_alias}, \decl{gadget_equations},
\decl{query_fits}, \decl{equation_on_support}, \decl{bounded_multiple},
\decl{bounded_span} and \decl{mixed_wire_psd} cover the physical lift
under the stated slack. The instance \decl{Linear.Example.raw_gap}
uses the word $0,1,2,0,1,2$ with $A=1,B=2$. It illustrates the raw
claim only.

\mapentry{\thmref{thm:entropy}.}
In \decl{Linear.Entropy}, \decl{majority_counts}, \decl{trim},
\decl{majority_translation}, \decl{translate_raw},
\decl{forced_product} and \decl{forced_closure} give
\lemref{lem:majority} and its forcing implication.
The declarations \decl{minterm_permutation}, \decl{odd_flip} and
\decl{bethe_identity} prove the invariance of the reduced binary-parent
expression for symmetric information functions invariant under literal
flips. The reduction to this expression is in the paper.

\mapentry{\thmref{thm:mod}, circuit.}
In \decl{Modular}, \decl{cell_spec}, \decl{ripple_spec},
\decl{subtract_spec}, \decl{reduce_once_spec}, \decl{division_round},
\decl{divide_spec}, \decl{widened_add} and \decl{addMod_spec} check
the arithmetic operations. The declarations \decl{canonical_negation},
\decl{negation_bus}, \decl{or_canonical}, \decl{walk_cancel},
\decl{order_independent}, \decl{accumulate_spec}, \decl{modular_unsat}
and \decl{nonlinear_increment} check the canonical test, cancellation
for supplied digits and the syndrome identity. The cost model is
checked by \decl{ripple_gate_count}, \decl{round_gate_bound} and
\decl{circuit_gate_bound}.

\mapentry{\thmref{thm:mod}, positivity.}
In \decl{Gram}, \decl{proportional_compression},
\decl{hermitian_compression}, \decl{quadratic_congruence},
\decl{pair_bound}, \decl{dominance_bound}, \decl{strict_dominance_pd}
and \decl{hermitian_psd} give the matrix implications in
\lemref{lem:compress} for exact rational real and imaginary parts
with rational majorants. In \decl{Lift}, \decl{minimum_exists},
\decl{minimum_charge}, \decl{translate_pair}, \decl{union_charge}
and \decl{pair_admission} check the combinatorial bound of
\lemref{lem:lift}. The declarations \decl{fiber_orthogonal},
\decl{average_identity}, \decl{joint_psd} and
\decl{joint_psd_by_dominance} prove the averaging and positivity
implications for supplied expansions and shared sampling data.

\mapentry{\thmref{thm:mod}, polynomial calculus.}
In \decl{Fourier}, \decl{coprime_unit}, \decl{divisor_unit},
\decl{power_unit}, \decl{cyclic_orthogonality},
\decl{principal_power_gap}, \decl{cyclic_power_sum} and
\decl{subgroup_orthogonality} treat units and orthogonality given
the root identities. In the same namespace,
\decl{Table.fourier_inversion}, \decl{Table.synth_zero_iff},
\decl{Region.projection_synthesis} and \decl{Region.projection_zero_iff}
give inversion and the regional criterion for the supplied tables.
In \decl{PC}, \decl{Components.regroup},
\decl{Components.translate_kernel}, \decl{EquationChart.zero},
\decl{Model.product_zero}, \decl{Model.induction} and
\decl{Model.no_refutation} verify the line invariant under its
substitution hypotheses. The declarations \decl{prime_divisor_order},
\decl{embed_injective}, \decl{embed_add}, \decl{embed_negate},
\decl{embed_terminal}, \decl{all_prime_orders} and \decl{all_prime_pc}
check the characteristic choice and the conclusion given the selected
model.

\mapentry{\thmref{thm:exchange}.}
In \decl{PC}, \decl{pattern_product}, \decl{Chart.zero_iff} and
\decl{sectionInvariant} check the pattern argument given realization
by sections. The bound \decl{PC.budget_coprime} selects the common
orders. In \decl{PC.Network}, \decl{Export}, \decl{Legal},
\decl{legal_excludes}, \decl{transcript_safe} and
\decl{repeated_exchanges} specify the rules and verify induction for
a supplied network with the witness and projection properties.

\par\endgroup

\subsection{Steps supplied by the mathematical proofs}

The following ingredients remain in prose. The formal development
proves finite implications and does not construct either asymptotic
family end to end.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Sections~\ref{sec:walk}, \ref{sec:xor} and \ref{sec:circuit}
prove the shear gap, enumerate visits with multiplicity, round buckets,
estimate walk products and monochromatic probabilities, and construct
the two expanding schedules at all sufficiently large lengths.
\item \secref{sec:entropy} derives the uniform-support Shannon maxima,
the SA-only closure argument, the directional derivative for concave
signed sums, the translations from the true law and the reduction of
factor entropy to parent mutual informations.
\item \secref{sec:circuit} supplies the prime sizes and search, the
probabilistic rank and distance argument, conditional enumeration,
digit data, and transfer of the nonaffine plane by surjectivity.
Compilation of the descriptions to a numbered gate graph is outside
the formal operation count.
\item \secref{sec:transport} proves the path and pure-index bounds,
constructs the transported complex moments and their matrix, estimates
the bias, and derives exact support. The use of arbitrary complex
roots of unity here lies outside the Gaussian-rational matrix proof.
\item \secref{sec:lift} constructs the conditional fiber laws, kernel
translations, actual coset expansions and shared sampling tables.
The nonlinear Boolean marginals, gate readouts and their consistency
are instantiated here.
\item Sections~\ref{sec:pc} and \ref{sec:exchange} construct the
cyclotomic extension, embed constants, supply the principal-root
identities and instantiate the Fourier tables, transports, equation
and pattern data, sections and common witnesses for the actual circuit.
\item \secref{sec:cost} supplies the asymptotic estimates, padding,
degree and solver-cost comparisons and the simultaneous eventual
thresholds.
\end{itemize}

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}